\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[letterpaper,textwidth=5.9in,textheight=8.5in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{microtype}
\definecolor{mrink}{HTML}{173A48}
\usepackage[colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\inn}{in}
\newcommand{\eps}{\varepsilon}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\trunc}[1]{\Bigl[#1\Bigr]_+}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}
\hypersetup{pdfauthor={Kevin Cui},pdftitle={The strong Lefschetz property of generic complete intersections in arbitrary characteristic},pdflang={en-US}}

\begin{document}
\begin{center}
{\LARGE\bfseries The strong Lefschetz property of generic\\[3pt] complete intersections in arbitrary characteristic\par}
\medskip
{\large\href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui}\par}
\smallskip
{\small 3 January 2027\par}
\end{center}

\begin{abstract}
We prove that, over a field of any characteristic, an Artinian complete intersection defined by generic homogeneous polynomials has the strong Lefschetz property. Consequently Fr\"oberg's conjecture holds in every characteristic for $n+1$ generic forms in $n$ variables. This case had been established in full generality in characteristic zero, through Stanley's theorem on monomial complete intersections, and in characteristic two. The proof is elementary. Given an algebra with a strong Lefschetz element $\ell$, we adjoin a new variable $y$ subject to a relation $F(\ell,y)$. Decomposing into Jordan strings reduces the problem to two variables, where each individual multiplication map is made of maximal rank by some monomial, and semicontinuity combines these choices. The inductive step has substantial precedents in work of Capaverde and Gao and of Trung on Gr\"obner bases; we isolate it, close the induction, and give a complete proof. We also give an explicit witness over a rational function field in one variable. Finally, the same lemma shows that every Artinian complete intersection, in any characteristic, has a strong Lefschetz element with matrix coefficients.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $k$ be a field and let $A=\bigoplus_{i=0}^{c}A_i$ be a standard graded Artinian $k$-algebra, so that $A_0=k$ and $A$ is generated by $A_1$. A linear map has \emph{maximal rank} if it is injective or surjective. An element $\ell\in A_1$ is a \emph{strong Lefschetz element} if multiplication $\ell^g\colon A_i\to A_{i+g}$ has maximal rank for all $i\ge0$ and $g\ge1$, and $A$ has the \emph{strong Lefschetz property} (SLP) if such an element exists. See \cite{HMM,MN} for background.

Stanley \cite{St} and Watanabe \cite{Wa} proved that in characteristic zero every monomial complete intersection $k[x_1,\dots,x_n]/(x_1^{d_1},\dots,x_n^{d_n})$ has the SLP; Reid, Roberts and Roitman \cite{RRR} gave a purely algebraic proof. By semicontinuity, a complete intersection defined by general forms of fixed degrees then also has the SLP \cite[Section~3]{MN}. A well-known consequence is that $n+1$ general forms in $n$ variables generate an ideal whose quotient has the Hilbert series predicted by Fr\"oberg \cite{Fr}; see \cite[Theorem~1.5]{MS}, \cite[Section~3]{Pa} and \cite{MMR1,MMR2}.

In positive characteristic the argument through monomial complete intersections breaks down. For instance $k[x,y]/(x^p,y^p)$ fails the SLP in characteristic $p$ \cite{ZZ}. Cook \cite{Co}, Nicklasson \cite{Ni} and Lundqvist and Nicklasson \cite{LN} determined when monomial complete intersections have the SLP. For $n\ge3$ and all $d_i\ge2$, this happens only if the socle degree is less than $p$ or one degree dominates the others in a specific way \cite[Theorem~3.8]{LN}. The weak Lefschetz property in this setting has also been studied extensively \cite{BK,KV,KMRR}. The state of the generic problem is as follows.
\begin{itemize}
\item Moreno-Soc\'ias \cite[Theorem~1.5, Proposition~1.7]{MS} records the case of $n+1$ forms, and an equivalent of the SLP for generic complete intersections, only in characteristic zero, apart from $n\le3$, where the results of Fr\"oberg \cite{Fr} and Anick \cite{An} apply. Pardue \cite[Section~3]{Pa} likewise cites the case of $n+1$ forms for characteristic zero.
\item Lundqvist and Nicklasson call the case of $n+1$ forms ``the most attractive unproven part of the conjecture in positive characteristic'' \cite[Section~4.3]{LN}. They obtain partial results and observe that an attack by means of specific forms requires a choice other than pure powers for the first $n$ generators \cite[Remark~4.18]{LN}.
\item Fr\"oberg and Lundqvist ask whether one can give a construction that is valid also in positive characteristic \cite[Question~7.3]{FL}.
\item Trung \cite{Tr} proves cases with $n+1$ and $n+2$ generators in any characteristic, under a growth condition on the degrees.
\item Adiprasito, Oba, Papadakis and Petrotou use Parseval--Rayleigh identities to prove what they describe as the folklore fact that generic complete intersections have the SLP in characteristic two \cite[Corollary~4.7]{AOPP}. In odd characteristic $p$ their method gives only the injectivity of $\ell^{c-pi}\colon A_i\to A_{c-(p-1)i}$ for $i\le c/p$. The sequel \cite[Section~1.2]{AKOPP} notes that such $p$-anisotropy is not enough to imply the SLP.
\end{itemize}
The restriction continues to shape recent work. For example, the study of $n+1$ general quadrics in \cite{DGH} assumes characteristic zero or greater than $n$ so that the SLP is available, and recent alternative proofs of Stanley's theorem \cite{PT,JK} work in characteristic zero or in large characteristic.

\subsection{Results}

Throughout, $d_1,d_2,\dots$ denote positive integers. A \emph{generic} form of degree $d$ over $k$ is a linear combination of all monomials of degree $d$ whose coefficients are algebraically independent over $k$, and $K$ denotes the field they generate over $k$.

\begin{theorem}\label{thm:A}
Let $k$ be any field and let $f_1,\dots,f_n\in K[x_1,\dots,x_n]$ be generic forms of degrees $d_1,\dots,d_n$. Then $K[x_1,\dots,x_n]/(f_1,\dots,f_n)$ has the strong Lefschetz property. If $k$ is infinite, the tuples $(f_1,\dots,f_n)$ of forms over $k$ for which the quotient is an Artinian complete intersection with the strong Lefschetz property contain a nonempty Zariski open subset of the parameter space.
\end{theorem}

For a power series $\sum_{t\ge0}a_tz^t$ with integer coefficients, write $[\sum a_tz^t]_+$ for the sum of the terms preceding the first nonpositive coefficient.

\begin{theorem}\label{thm:B}
Let $k$ be any field and let $f_1,\dots,f_{n+1}\in K[x_1,\dots,x_n]$ be generic forms of degrees $d_1,\dots,d_{n+1}$. Then
\[
\Hilb\bigl(K[x_1,\dots,x_n]/(f_1,\dots,f_{n+1})\bigr)=\trunc{\frac{\prod_{i=1}^{n+1}(1-z^{d_i})}{(1-z)^n}}.
\]
If $k$ is infinite, the same holds for all tuples in a nonempty Zariski open subset of the parameter space over $k$.
\end{theorem}

The core of the proof is an extension theorem. In characteristic zero, Harima and Watanabe \cite[Theorem~28]{HW03} showed that free extensions preserve the SLP, and Herzog and Popescu \cite{HP} (see also \cite{Po}) gave a linear algebra proof for simple extensions $A[y]/(F)$ of Gorenstein algebras. In positive characteristic already $F=y^d$ can fail. We ask only that some $F$ works.

\begin{theorem}\label{thm:C}
Let $k$ be infinite, let $A$ be a standard graded Artinian $k$-algebra whose Hilbert function is symmetric, let $\ell$ be a strong Lefschetz element of $A$, and let $d\ge1$. For general $F\in k[u,y]_d$, the image of $y$ is a strong Lefschetz element of $A[y]/(F(\ell,y))$.
\end{theorem}

Theorem~\ref{thm:A} follows by induction on $n$. Section~\ref{sec:explicit} replaces the general choice by the explicit forms $f_1=x_1^{d_1}$ and $f_i=\sum_{a=0}^{d_i}w^{a^2}x_{i-1}^{d_i-a}x_i^{a}$, with $w$ a single indeterminate.

Finally, if the relations are kept fixed and the Lefschetz element is allowed matrix coefficients, the conclusion holds for all complete intersections.

\begin{theorem}\label{thm:D}
Let $k$ be any field and let $A$ be any standard graded Artinian complete intersection over $k$. There exist $r\ge1$ and $L\in A_1\otimes_k\Mat_r(k)$ such that every map $L^g\colon A_i\otimes_kk^r\to A_{i+g}\otimes_kk^r$ has maximal rank.
\end{theorem}

\subsection{Methods and precedents}

The framework comes from Herzog and Popescu \cite{HP}: exchanging the roles of two nonzerodivisors \cite[Lemma~1.1]{HP}, intersecting finitely many open conditions, and building complete intersections in triangular form \cite[Corollary~2.1]{HP}. We combine it with the decomposition of $(A,\ell)$ into cyclic $k[u]$-modules, as used by Harima and Watanabe \cite{HW03,HW07} and by Lindsey \cite{Li}, who splits $M\otimes k[y]/(y^m)$ into a sum of two-variable modules. The same module-theoretic viewpoint is used in positive characteristic in \cite[Section~6]{KMRR}.

What makes the argument insensitive to the characteristic is that the Lefschetz element is held fixed, equal to the new variable $y$, while the relation $F$ varies. Whether $y^g$ has maximal rank in a given degree on $A[y]/(F(\ell,y))$ translates into whether $F$ has maximal rank on an auxiliary module, and there, for each string and each degree separately, some monomial $F$ works. All these conditions are open conditions on one space of forms $F$, so a single $F$ serves every power of the same element $y$.

The inductive step itself has substantial precedents in the work of Capaverde and Gao \cite{CG} and Trung \cite{Tr} on initial ideals of generic complete intersections. A matrix nonsingularity asserted in \cite[Proposition~3.16]{CG}, together with \cite[Corollary~3.11]{CG}, amounts to Theorem~\ref{thm:C} for generic complete intersections, and Trung \cite[Corollary~3.9]{Tr} writes out the resulting structure of the standard monomials. Both papers take the inductive hypothesis from Moreno-Soc\'ias \cite{MS}, who assumes characteristic zero, neither closes the induction on the number of variables for this property, and the proof in \cite{CG} is sketched. We discuss this in detail in Section~\ref{sec:cg}. Our contribution is to isolate the step, close the induction, and supply a short complete proof that is valid in every characteristic, for degrees in any order, and for any algebra with symmetric Hilbert function and the SLP.

\subsection{Organisation}

Section~\ref{sec:prelim} collects preliminaries. Section~\ref{sec:main} proves Theorems~\ref{thm:A}--\ref{thm:C}. Section~\ref{sec:explicit} gives the explicit construction. Section~\ref{sec:cons} records consequences, and Section~\ref{sec:cg} compares with \cite{CG,Tr}. Section~\ref{sec:matrix} proves Theorem~\ref{thm:D}. Section~\ref{sec:limits} discusses limitations and Section~\ref{sec:checks} describes computational checks.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}

For a graded vector space $M$ we write $h_M(t)=\dim_kM_t$, with $h_M(t)=0$ outside the support, and $\Hilb(M)=\sum_th_M(t)z^t$. The Hilbert function of $A=\bigoplus_{i=0}^cA_i$ with $A_c\ne0$ is \emph{symmetric} if $h_A(i)=h_A(c-i)$ for all $i$. If $k$ is infinite and $V$ is an affine space over $k$, a property holds for \emph{general} points of $V$ if it holds on a nonempty Zariski open subset. Finitely many such subsets have nonempty intersection containing $k$-points. The locus where a matrix with polynomial entries has at least a given rank is open.

\subsection{Centered modules}

\begin{definition}\label{def:centered}
Let $M$ be a finite-dimensional $\mathbb Z$-graded $k$-vector space, let $u$ be a linear operator on $M$ of degree one, and let $c\in\mathbb Z$. We say that $(M,u)$ is \emph{Lefschetz centered at $c$} if for all $i\in\mathbb Z$ and $g\ge1$ the map $u^g\colon M_i\to M_{i+g}$ is injective when $2i+g\le c$ and surjective when $2i+g\ge c$.
\end{definition}

Thus the maps between degrees symmetric about $c/2$ are bijective. For an algebra of socle degree $c$ this is the SLP in the narrow sense of \cite[Definition~3.18]{HMM} (as cited in \cite[Remark~2.2]{MCIM}), also called the strong Stanley property \cite[Definition~1.5]{CG}. A direct sum of modules that are Lefschetz centered at the same $c$ is again Lefschetz centered at $c$, because the required direction depends only on $(i,g)$.

We regard $(M,u)$ as a graded $k[u]$-module and write $J(a,m)=(k[u]/(u^m))(-a)$ for the cyclic module, or \emph{string}, occupying the degrees $a,\dots,a+m-1$.

\begin{lemma}\label{lem:strings}
The pair $(M,u)$ is Lefschetz centered at $c$ if and only if $M\cong\bigoplus_jJ(a_j,m_j)$ with $2a_j+m_j-1=c$ for all $j$.
\end{lemma}

\begin{proof}
On $J(a,m)$ with $2a+m-1=c$, the map $u^g$ from degree $i$ to degree $i+g$ fails to be injective only if $a\le i\le a+m-1<i+g$, which gives $2i+g>2a+m-1=c$. It fails to be surjective only if $i<a\le i+g\le a+m-1$, which gives $2i+g<c$. This proves sufficiency.

Conversely, every finite-dimensional graded $k[u]$-module is a direct sum of strings, by the graded structure theorem for modules over a principal ideal domain \cite[Section~2]{Li}. If some summand $J(a,m)$ has $2a+m-1<c$, then $u^m\colon M_a\to M_{a+m}$ is not injective although $2a+m\le c$. If $2a+m-1>c$, then $u^m\colon M_{a-1}\to M_{a+m-1}$ is not surjective although $2(a-1)+m\ge c$.
\end{proof}

\begin{lemma}\label{lem:equiv}
Let $A$ be a standard graded Artinian algebra with Hilbert function symmetric about $c/2$, and let $\ell\in A_1$. Then $\ell$ is a strong Lefschetz element if and only if $(A,\ell)$ is Lefschetz centered at $c$.
\end{lemma}

\begin{proof}
If $\ell$ is a strong Lefschetz element, each $\ell^{c-2i}\colon A_i\to A_{c-i}$ with $2i<c$ is bijective. Given $i$ and $g$, the map $\ell^g\colon A_i\to A_{i+g}$ is a first factor of $\ell^{c-2i}\colon A_i\to A_{c-i}$ if $2i+g\le c$, and a last factor of $\ell^{2(i+g)-c}\colon A_{c-i-g}\to A_{i+g}$ if $2i+g\ge c$. The converse is immediate.
\end{proof}

Both lemmas are standard; compare \cite{HW03,HW07,Li} and \cite[Section~2]{MCIM}.

\subsection{An interval lemma in two variables}

\begin{lemma}\label{lem:interval}
Let $Q=k[u,y]/(u^m,y^e)$ with $m,e\ge1$. For $s\ge0$ and $d\ge1$ put $a=\min(d,\max(0,e-1-s))$. Then multiplication by $u^{d-a}y^a$ from $Q_s$ to $Q_{s+d}$ has maximal rank.
\end{lemma}

\begin{proof}
The monomials $u^{t-b}y^b$ in $Q_t$ are indexed by the exponents $b$ in the interval of integers
\[
I(t)=[\max(0,t-m+1),\ \min(t,e-1)].
\]
Multiplication by $u^{d-a}y^a$ sends the basis vector $b\in I(s)$ to $b+a$ if $b+a\in I(s+d)$ and to zero otherwise, since $b+a\in I(s+d)$ says exactly that both exponents stay in range. The rank is therefore $|(I(s)+a)\cap I(s+d)|$. Assume both intervals are nonempty and put $t=s+d$.
\begin{itemize}
\item If $t\le e-1$, then $a=d$. Both $I(s)+d$ and $I(t)$ end at $t$, and their left endpoints are $\max(d,t-m+1)$ and $\max(0,t-m+1)$, so $I(s)+d\subseteq I(t)$.
\item If $s\ge e-1$, then $a=0$. Both intervals end at $e-1$ and $I(t)\subseteq I(s)$.
\item If $s<e-1<t$, then $a=e-1-s$. Both $I(s)+a$ and $I(t)$ end at $e-1$, so one contains the other.
\end{itemize}
\end{proof}

\begin{corollary}\label{cor:general}
Let $k$ be infinite. Fix $d,e\ge1$ and a finite set $\mathcal M$ of positive integers.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For general $F\in k[u,y]_d$, multiplication $F\colon Q_s\to Q_{s+d}$ has maximal rank for all $Q=k[u,y]/(u^m,y^e)$ with $m\in\mathcal M$ and all $s$.
\item For general $(\lambda_1,\dots,\lambda_d)\in(k[u,y]_1)^d$, the product $F=\lambda_1\cdots\lambda_d$ has the same property.
\end{enumerate}
\end{corollary}

\begin{proof}
Only finitely many $s$ give a nonzero source and target. For each $(m,s)$ the maximal rank condition is open on the parameter space, which is an affine space in both cases, and it is nonempty by Lemma~\ref{lem:interval}, a monomial being a product of linear forms.
\end{proof}

Part (a) is close in spirit to Fr\"oberg's treatment of two variables \cite{Fr}. Part (b) is the case $\mu=(1^d)$ of the $\mu$-Lefschetz property of \cite[Section~2.3]{FLOS}. No single monomial serves all $m$: for instance, when $d=1$, the choice $y$ fails on $(m,e,s)=(2,1,0)$ and the choice $u$ fails on $(1,2,0)$.

\section{The extension theorem and the main results}\label{sec:main}

For a graded $k[u]$-module $M$ and $F\in k[u,y]_d$, put $M[y]=M\otimes_kk[y]$ and $M_F=M[y]/F\,M[y]$.

\begin{theorem}\label{thm:ext}
Let $k$ be infinite, let $(M,u)$ be Lefschetz centered at $c$, and let $d\ge1$. There is a nonempty open set $U\subseteq k[u,y]_d$ such that for every $F\in U$ the coefficient of $y^d$ in $F$ is nonzero and $(M_F,y)$ is Lefschetz centered at $c+d-1$.
\end{theorem}

\begin{proof}
The functor $M\mapsto M_F$ commutes with direct sums and shifts. By Lemma~\ref{lem:strings} it suffices to treat $M=J(0,m)$ with $c=m-1$ and then intersect the open sets obtained for the finitely many lengths $m$ occurring in $M$.

Let $R=k[u,y]/(u^m)$ and $N=R/(F)$, and assume the coefficient of $y^d$ in $F$ is nonzero. Then $F$ is, up to a unit, monic in $y$, so $F$ is a nonzerodivisor on $R$ and $N$ is free over $k[u]/(u^m)$ with basis $1,y,\dots,y^{d-1}$. In particular $N_t=0$ for $t>m+d-2$.

Fix $g\ge1$ and $t\in\mathbb Z$ and put $Q=R/(y^g)$. Since $F$ and $y^g$ are both nonzerodivisors on $R$,
\begin{equation}\label{eq:swap}
\dim(N/y^gN)_t=\dim\coker(F\colon Q_{t-d}\to Q_t),\qquad h_N(t)-h_N(t-g)=h_Q(t)-h_Q(t-d).
\end{equation}
The first identity holds because both sides compute $(R/(F,y^g))_t$. In the second, both sides are the coefficient of $z^t$ in $(1-z^d)(1-z^g)\Hilb(R)$.

Now $h_Q(j)=|I(j)|$ is symmetric about $(m+g-2)/2$ and unimodal. Hence $h_Q(t-d)\le h_Q(t)$ if $2(t-d)+d\le m+g-2$, and $h_Q(t-d)\ge h_Q(t)$ if $2(t-d)+d\ge m+g-2$. These conditions read $2t-g\le m+d-2$ and $2t-g\ge m+d-2$ respectively. Suppose $F\colon Q_{t-d}\to Q_t$ has maximal rank. In the first case it is injective, so by \eqref{eq:swap} $\dim(N/y^gN)_t=h_N(t)-h_N(t-g)$ and $y^g\colon N_{t-g}\to N_t$ is injective. In the second case it is surjective, so $(N/y^gN)_t=0$ and $y^g\colon N_{t-g}\to N_t$ is surjective.

If $t<0$ or $t-g>m+d-2$, both $N_{t-g}$ and $N_t$ vanish, and if $g>m+d-2$ one of them vanishes. Let $U$ be the intersection of the set where the coefficient of $y^d$ is nonzero with the open sets given by Corollary~\ref{cor:general}(a) for $e=g$, $1\le g\le m+d$.
\end{proof}

The exchange \eqref{eq:swap} is the device of \cite[Lemma~1.1]{HP}; compare also \cite[Proposition~2.7]{Co}.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $c$ be the socle degree of $A$ and view $A$ as a $k[u]$-module through $u\mapsto\ell$. By Lemma~\ref{lem:equiv}, $(A,\ell)$ is Lefschetz centered at $c$. For $F\in U$ as in Theorem~\ref{thm:ext}, the algebra $B=A[y]/(F(\ell,y))$ equals $A_F$ as a $k[y]$-module. Its Hilbert function is symmetric about $(c+d-1)/2$, so $y$ is a strong Lefschetz element of $B$.
\end{proof}

\begin{remark}
Iarrobino, Macias Marques and McDaniel \cite[Theorem~2.5]{IMM} prove that the generic linear Jordan type of a free extension is at least that of the corresponding tensor product in the dominance order. This is consistent with a general $F$ doing better than $y^d$. Theorem~\ref{thm:C} shows that in the present setting the improvement is always complete, even though we use the fixed element $y$.
\end{remark}

\subsection{Proofs of the main theorems}

Let $S=k[x_1,\dots,x_n]$. For fixed degrees $\mathbf d=(d_1,\dots,d_n)$ let $c=\sum_i(d_i-1)$ and let $h$ be the Hilbert function of a complete intersection of type $\mathbf d$, so $\sum h(t)z^t=\prod_i(1-z^{d_i})/(1-z)^n$. It is symmetric about $c/2$ and unimodal \cite[Proposition~2.2]{MS}.

\begin{lemma}\label{lem:witness}
Let $k$ be infinite. There are forms $f_i\in k[x_1,\dots,x_i]_{d_i}$, each monic in $x_i$ up to a scalar, such that $f_1,\dots,f_n$ is a regular sequence and $x_n$ is a strong Lefschetz element of $S/(f_1,\dots,f_n)$.
\end{lemma}

\begin{proof}
Induct on $n$. For $n=1$ take $f_1=x_1^{d_1}$. Given $A'=k[x_1,\dots,x_{n-1}]/(f_1,\dots,f_{n-1})$ with strong Lefschetz element $x_{n-1}$, choose $F$ as in Theorem~\ref{thm:C} and put $f_n=F(x_{n-1},x_n)$. Then $A=A'[x_n]/(f_n)$ is free of rank $d_n$ over $A'$, hence Artinian, so $f_1,\dots,f_n$ is a regular sequence in $S$, and $x_n$ is a strong Lefschetz element of $A$.
\end{proof}

For forms $g_1,\dots,g_r$ of fixed degrees, $\dim(S/(g_1,\dots,g_r))_t$ equals $\dim S_t$ minus the rank of the Macaulay matrix whose columns are the products of the $g_i$ with monomials of complementary degree. Each condition $\dim(S/(g))_t\le b$ is therefore open, and is cut out by minors with coefficients in the prime field.

\begin{lemma}\label{lem:open}
Let $W\subseteq\prod_{i=1}^nS_{d_i}\times S_1$ be the set of $(f_1,\dots,f_n,\ell)$ such that $(S/(f))_{c+1}=0$ and
\[
\dim(S/(f,\ell^g))_t\le\max(h(t)-h(t-g),0)\qquad\text{for all }1\le g\le t\le c.
\]
Then $W$ is open, and on $W$ the sequence $f$ is regular and $\ell$ is a strong Lefschetz element of $S/(f)$. The same holds after any extension of $k$.
\end{lemma}

\begin{proof}
Openness was just noted. If $(S/(f))_{c+1}=0$, the quotient is Artinian, so the $n$ forms $f_i$ constitute a homogeneous system of parameters and hence a regular sequence \cite[Theorem~2.1.2]{BH}. Then $h_{S/(f)}=h$, the reverse inequalities hold automatically, and equality means that $\ell^g\colon A_{t-g}\to A_t$ has maximal rank. Maps with $t>c$ or $t<g$ are trivially of maximal rank.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Suppose first that $k$ is infinite. By Lemma~\ref{lem:witness}, $W$ is nonempty. The projection of $W$ to $\prod_iS_{d_i}$ is the union of the slices of $W$ at fixed $\ell\in S_1$, hence open and nonempty.

For arbitrary $k$, apply this over an algebraic closure $\bar k$. For each defining condition of $W$ choose one minor of the required size that does not vanish at the witness. The product $P(f,\ell)$ of these minors is a nonzero polynomial, and $W$ contains its nonvanishing locus. So $P(f,\ell)$ remains nonzero as a polynomial in $\ell$ when $f$ is generic, and the fiber of $W$ over the generic tuple $f$ is a nonempty open subscheme of the affine space of linear forms over $K$. As $K$ is infinite, this fiber has a $K$-point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Write $e=d_{n+1}$ and $b(t)=\max(h(t)-h(t-e),0)$. Let $V'\subseteq\prod_{i=1}^{n+1}S_{d_i}$ be the open set where $(S/(f_1,\dots,f_n))_{c+1}=0$ and $\dim(S/(f_1,\dots,f_{n+1}))_t\le b(t)$ for $0\le t\le c$. On $V'$ the first $n$ forms are a regular sequence, so equality holds in every degree.

If $k$ is infinite, take $f_1,\dots,f_n$ from Lemma~\ref{lem:witness} and $f_{n+1}=x_n^e$. This point lies in $V'$. For arbitrary $k$ the set $V'$ is nonempty over $\bar k$ and therefore contains the generic point.

It remains to identify $\sum_tb(t)z^t$ with the truncated series. The coefficient of $z^t$ in $(1-z^e)\sum h(j)z^j$ is $h(t)-h(t-e)$. On $V'$ we have $b(t)=\dim(S/(f_1,\dots,f_{n+1}))_t$, and since this algebra is standard graded, $b(t)=0$ implies $b(t')=0$ for all $t'>t$. As $b(0)=1$, the degrees with $b(t)>0$ form an initial segment, which is the claim.
\end{proof}

That one example suffices is \cite[Proposition~1.4]{MS}; the direct argument above avoids Fr\"oberg's lexicographic inequality.

\section{An explicit construction}\label{sec:explicit}

\begin{proposition}\label{prop:explicit}
Let $k$ be any field, let $w$ be an indeterminate, and put
\[
F_d(u,y)=\sum_{a=0}^{d}w^{a^2}u^{d-a}y^a\in k(w)[u,y].
\]
For all $m,e\ge1$ and all $s$, multiplication by $F_d$ from $Q_s$ to $Q_{s+d}$ has maximal rank, where $Q=k(w)[u,y]/(u^m,y^e)$. Consequently, for every $(M,u)$ over $k(w)$ that is Lefschetz centered at $c$, the pair $(M_{F_d},y)$ is Lefschetz centered at $c+d-1$.
\end{proposition}

\begin{proof}
In the notation of Lemma~\ref{lem:interval}, let $I(s)=[x_0,x_1]$ and $I(s+d)=[t_0,t_1]$ be nonempty. The matrix entry from $b$ to $b'$ is $w^{(b'-b)^2}$ if $0\le b'-b\le d$ and zero otherwise. We have $x_0\le t_0\le x_0+d$ and $x_1\le t_1\le x_1+d$.

Suppose first $|I(s)|\le|I(s+d)|$. Put $N=|I(s)|$ and $a^*=t_0-x_0$. Then $I(s)+a^*\subseteq I(s+d)$, since the two intervals have the same left endpoint and the first is no longer. Consider the minor on rows $I(s)$ and columns $I(s)+a^*$. For any bijection $\pi$ contributing to it, $\sum_b(\pi(b)-b)=Na^*$. Writing $\delta_b=\pi(b)-b$, the identity $\sum_b\delta_b^2-N(a^*)^2=\sum_b(\delta_b-a^*)^2$ gives $\sum_b(\pi(b)-b)^2\ge N(a^*)^2$ with equality only if every shift equals $a^*$. So the lowest term of the minor is $\pm w^{N(a^*)^2}$ and the minor is nonzero.

If $|I(s)|>|I(s+d)|$, put $N=|I(s+d)|$ and $a^*=t_1-x_1$ and use columns $I(s+d)$ and rows $I(s+d)-a^*$. The right endpoint of these rows is $x_1$, so they lie in $I(s)$, and the same computation applies.

The last assertion follows from the proof of Theorem~\ref{thm:ext}, which uses Corollary~\ref{cor:general}(a) only to produce one $F$ with these properties.
\end{proof}

\begin{corollary}\label{cor:explicit}
Over $k(w)$, the forms
\[
f_1=x_1^{d_1},\qquad f_i=\sum_{a=0}^{d_i}w^{a^2}x_{i-1}^{\,d_i-a}x_i^{\,a}\quad(2\le i\le n)
\]
define a complete intersection on which $x_n$ is a strong Lefschetz element. Adjoining $x_n^{d_{n+1}}$ gives an ideal with the Hilbert series of Theorem~\ref{thm:B}.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:explicit} applies to every module over $k(w)$, including those built with the same $w$ at earlier stages. Induct as in Lemma~\ref{lem:witness}.
\end{proof}

This answers \cite[Question~7.3]{FL}, at the cost of coefficients in a rational function field. For each fixed degree sequence, all but finitely many specializations of $w$ in an algebraic closure of $k$ work, so a witness exists over a sufficiently large finite extension.

\section{Consequences}\label{sec:cons}

Statements about generic forms hold over any field $k$; those about general forms assume that $k$ is infinite.

\begin{corollary}[Maximal rank and $\mu$-Lefschetz properties]\label{cor:mrp}
Let $A$ be a general complete intersection and $d\ge1$. For a general form $G\in A_d$, and for $G=\lambda_1^{\mu_1}\cdots\lambda_q^{\mu_q}$ with $\mu$ any partition of $d$ and $\lambda_1,\dots,\lambda_q\in A_1$ general, every multiplication $G\colon A_i\to A_{i+d}$ has maximal rank.
\end{corollary}

\begin{proof}
Specialize $G$ to $\ell^d$, or every $\lambda_j$ to $\ell$, for a strong Lefschetz element $\ell$.
\end{proof}

The second statement is the $\mu$-Lefschetz property introduced in \cite[Section~2.3]{FLOS}, where it is asked whether quotients by $r$ generic forms satisfy it for all $\mu$ \cite[Problem~I]{FLOS}. Corollary~\ref{cor:mrp} gives a positive answer for $r=n$ in every characteristic.

Following \cite[Section~1]{MS}, a homogeneous element $a\in A_e$, $e\ge1$, is an \emph{almost nonzerodivisor} if $\Hilb(A/(a))=[(1-z^e)\Hilb(A)]_+$.

\begin{corollary}[{Moreno-Soc\'ias's Conjecture~1.6 \cite{MS} for complete intersections}]\label{cor:ms}
Let $A$ be a generic complete intersection over $K$. For every nonzero linear form $\ell\in k[x_1,\dots,x_n]_1$ and every $e\ge1$, the power $\ell^e$ is an almost nonzerodivisor on $A$.
\end{corollary}

\begin{proof}
A change of coordinates over $k$ carries $\ell$ to $x_n$ and acts linearly and invertibly on the coefficients of the generic forms, so it preserves the Hilbert series of $A/(\ell^e)$. For $\ell=x_n$, the slice of $W$ at $x_n$ is open and, by Lemma~\ref{lem:witness} over $\bar k$, nonempty. Hence $x_n$ is a strong Lefschetz element of $A$, and the last paragraph of the proof of Theorem~\ref{thm:B} applies.
\end{proof}

Moreno-Soc\'ias proved this for complete intersections with $n\ge4$ only in characteristic zero \cite[Proposition~1.7]{MS}, and assumed it from \cite[Section~2]{MS} onward. The results deduced there now hold in every characteristic. These include the Hilbert series of the sections $x_n^eA/x_n^{e+1}A$ \cite[Proposition~2.4]{MS}, the bound $\rho(n,n)\ge1$ in \cite[Question~1.8]{MS}, and ``orderly filling up by sections'' for complete intersections \cite[Proposition~4.4]{MS}. Likewise Theorem~\ref{thm:B} supplies the input that \cite[Theorem~3.1]{BDG} takes from Stanley's theorem for an arbitrary infinite field.

\begin{corollary}[Standard monomials]\label{cor:grevlex}
Let $I$ be a generic complete intersection ideal and let $\cB_i$ be the set of monomials of degree $i$ outside the initial ideal $\inn(I)$ for the degree reverse lexicographic order with $x_n$ smallest. Then $\cB_{c-i}=x_n^{c-2i}\cB_i$ whenever $2i\le c$.
\end{corollary}

\begin{proof}
For this order $\inn(I:x_n^g)=(\inn(I):x_n^g)$ \cite[Proposition~15.12]{Ei}. Thus $x_n^g$ is injective on $(S/I)_i$ if and only if it is injective on $(S/\inn(I))_i$. By the proof of Corollary~\ref{cor:ms}, $x_n^{c-2i}\colon\cB_i\to\cB_{c-i}$ is injective, and the two sets have equal size.
\end{proof}

This transfer between an ideal and its initial ideal is the one used by Wiebe \cite{Wi}; see also \cite{ACP,CP}. The conclusion is \cite[Lemma~3.4]{CG} and \cite[Proposition~2.2(3)]{Tr}.

\begin{corollary}[Iterated extensions]\label{cor:iter}
Let $k$ be infinite and let $A$ be as in Theorem~\ref{thm:C}, for example a Gorenstein algebra with the SLP. Fix $d_1,\dots,d_r\ge1$ and let $\cP_i$ be the affine space of forms of degree $d_i$ in $A[y_1,\dots,y_i]$ that are monic in $y_i$. There is a nonempty open $\mathcal U\subseteq\prod_i\cP_i$ such that for $(F_1,\dots,F_r)\in\mathcal U$, the element $y_r$ is a strong Lefschetz element of $A[y_1,\dots,y_r]/(F_1,\dots,F_r)$.
\end{corollary}

\begin{proof}
For every tuple the quotient is free over $A$ on the monomials $\prod_iy_i^{b_i}$ with $b_i<d_i$. In the induced $k$-basis the matrices of multiplication by powers of $y_r$ depend polynomially on the coefficients, so the set $\mathcal U$ where they all have maximal rank is open. Applying Theorem~\ref{thm:C} one variable at a time, and rescaling each $F$ to be monic, shows that $\mathcal U$ is nonempty.
\end{proof}

This is a generic and characteristic-free counterpart of \cite[Corollary~2.1]{HP}.

\section{Relation to the work of Capaverde--Gao and Trung}\label{sec:cg}

Numbering in this section refers to arXiv:1711.05309v2 for \cite{CG} and arXiv:1803.04997v2 for \cite{Tr}.

Capaverde and Gao add a generic form $g$ of degree $d$ in one further variable $z$. Let $A=K[x_1,\dots,x_n]/J$ be the generic complete intersection obtained by setting $z=0$, with socle degree $\delta$ and $a_j=\dim A_j$. Let $M_i$ be the matrix of $g\colon(A[z])_i\to(A[z])_{i+d}$, divided into blocks $\Gamma_{j,l}$ from the summand $z^{i-j}A_j$ to the summand $z^{i+d-l}A_l$.

\paragraph{The same family of relations.} To show that determinants are nonzero, \cite[Lemma~3.6]{CG} uses only the coefficients $c_s$ of the monomials $x_n^sz^{d-s}$ in $g$. This amounts to looking at our forms $F(\ell,y)$ with $\ell=x_n$ and $y=z$.

\paragraph{The same statement.} For $\lfloor(\delta-d)/2\rfloor<i<\delta-d$, the proof of \cite[Proposition~3.16]{CG} asserts that the square submatrix $\Lambda_i$ formed by the row blocks $\delta-d-i\le j\le i$ and the column blocks $\delta-i\le l\le d+i$ is nonsingular. The remaining rows vanish in these columns. Put $e=2i+d-\delta+1$. The chosen columns are exactly the basis of $(A[z]/(z^e))_{d+i}$, so $\det\Lambda_i\ne0$ means that $g$ maps onto that space, that is, $(A[z]/(g,z^e))_{d+i}=0$. Equivalently
\[
z^e\colon(A[z]/(g))_{\delta-i-1}\longrightarrow(A[z]/(g))_{d+i}
\]
is bijective, and the two degrees add up to $\delta+d-1$, the socle degree of $A[z]/(g)$. For $i\ge\delta-d$ the same is given by \cite[Corollary~3.11]{CG}. For $i\le\lfloor(\delta-d)/2\rfloor$ we have $e\le d+1$, and it is enough that $g$ is injective modulo $z^e$. This follows because each diagonal block $\Gamma_{j,d+j}$ with $j\le i$ has full row rank by \cite[Lemma~3.6(i)]{CG}, an argument written out in the proof of \cite[Proposition~3.4]{Tr}. Taken together, these statements say that if $x_n$ is a strong Lefschetz element of $A$, then $z$ is one of $A[z]/(g)$.

\paragraph{The same matching.} The term selected in $\det\Lambda_i$ is
\[
c_d^{(2i+d-\delta+1)a_{d+i}}\,c_{d-1}^{(2i+d-\delta)(a_{d+i-1}-a_{d+i})}\cdots c_{\delta-2i}^{\,a_{\delta-i}-a_{\delta-i+1}}.
\]
The $x_n$-strings starting in degree $\delta-d-i+l$ are matched with constant shift $d-l$ in the degree on $A$, that is, shift $l$ in the exponent of $z$. On such a string, in the notation of Proposition~\ref{prop:explicit}, $I(s)=[0,e-1-l]$ and $I(s+d)=[l,e-1]$, so $a^*=l$ and the two matchings coincide.

\paragraph{Trung's structure theorem.} Using these statements, Trung \cite[Proposition~3.4, Corollary~3.9]{Tr} describes the initial ideal and the standard monomials $\mathcal F$ of $(I,g)$ for all $d_1\le\dots\le d_n\le d<\delta$. For instance $\mathcal F_{d+j+1}=z^3\mathcal F_{d+j-2}$ when $\delta-d=2j$. This structure expresses that $z$ is a strong Lefschetz element. The growth condition $d\ge\sigma$ enters only afterwards, in \cite[Proposition~3.8]{Tr}, and \cite{Tr} is stated for any characteristic.

\paragraph{Differences.}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Both papers import the hypothesis on $A$ from \cite{MS}, directly in \cite[Proposition~3.3]{CG} and through \cite[Lemmas~3.4 and~3.5]{CG} in \cite[Proposition~2.2]{Tr}. Their inductions on $n$ concern properties of initial ideals under restrictions on the degrees \cite[Theorem~3.19]{CG}, \cite[Theorem~3.1]{Tr}. Neither runs the induction for the property above or states a general result on the SLP or on $n+1$ forms. The introduction of \cite{Tr} and the thesis \cite{Tr21} still list the case of $n+1$ forms as known in characteristic zero.
\item For $\Lambda_i$, \cite{CG} says only that the proof is identical to that of \cite[Lemmas~3.7 and~3.8]{CG}. If $g$ is specialized to $\sum_sc_sx_n^sz^{d-s}$, the selected term does arise in a unique way: starting from the largest shift, the strings that require it must use that coefficient throughout, and one proceeds downward. The argument in \cite{CG} is made on the unspecialized matrix, where \cite[Lemma~3.6(ii)]{CG} allows $c_s$ to occur in further entries, and the sketch does not address this.
\item Of the published version of \cite{CG} we have seen only the publisher's preview and the zbMATH review. The ``infinite field $K$'' of the preprint has become a ``field $K$ of characteristic zero''. The introduction still announces a proof of the strong Lefschetz and strong Stanley properties and the same degree bound, and according to the review the main theorem is now Theorem~3.16. The published version cites \cite{Tr}, whose Example~3.11 gives a counterexample to the hypothesis of Proposition~3.16 of the preprint, so we do not know whether the argument for $\Lambda_i$ was retained.
\end{enumerate}
In the other direction, Corollary~\ref{cor:grevlex} justifies the use of this starting point in positive characteristic in \cite{Tr}.

\section{Strong Lefschetz elements with matrix coefficients}\label{sec:matrix}

An element $L=\sum_jx_j\otimes C_j\in A_1\otimes\Mat_r(k)$ acts on $A\otimes k^r$ by $\sum_jx_j\otimes C_j$.

\begin{definition}
Let $A$ be a standard graded Artinian algebra with Hilbert function symmetric about $c/2$. We say $A$ has the \emph{matrix strong Lefschetz property} if there are $r\ge1$ and $L\in A_1\otimes\Mat_r(k)$ such that $(A\otimes k^r,L)$ is Lefschetz centered at $c$.
\end{definition}

\begin{theorem}\label{thm:tensor}
Let $k$ be infinite and let $(M,u)$ and $(M',u')$ be Lefschetz centered at $c$ and $c'$. There are $q\ge1$ and $X,Y\in\Mat_q(k)$ such that $M\otimes M'\otimes k^q$ with the operator $T=u\otimes1\otimes X+1\otimes u'\otimes Y$ is Lefschetz centered at $c+c'$.
\end{theorem}

\begin{proof}
Decompose both modules into strings $J(a,m)$ and $J(a',e)$. The operator $T$ preserves each $J(a,m)\otimes J(a',e)\otimes k^q$, so it is enough to find $X,Y$ that work for all pairs $(m,e)$ that occur, with $J(0,m)\otimes J(0,e)=Q=k[u,u']/(u^m,u'^e)$.

Choose $q$ larger than every $m+e$. On the basis $\eps_j$, $j\in\mathbb Z/q$, put $X\eps_j=\alpha_j\eps_{j+1}$ and $Y\eps_j=\beta_j\eps_{j+1}$. Then $T^g$ maps $Q\otimes\eps_j$ to $Q\otimes\eps_{j+g}$ by multiplication with $\prod_{i=0}^{g-1}(\alpha_{j+i}u+\beta_{j+i}u')$. For $g<q$ these target blocks are distinct, so $T^g$ is the direct sum of $q$ such multiplications, and for $g\ge q$ every relevant target vanishes. For fixed $j$ and $g<q$, the $g$ pairs of coefficients involved are independent coordinates. By Corollary~\ref{cor:general}(b), applied to each $e$ and intersected, the set of coefficients for which this product has maximal rank on all relevant $(m,e,s)$ is open and nonempty. Intersect over $j$ and $g$. By symmetry and unimodality of $h_Q$, maximal rank means injectivity when $2s+g\le m+e-2$ and surjectivity when $2s+g\ge m+e-2$, so the direct sum over $j$ and over the strings is again of maximal rank.
\end{proof}

\begin{remark}
In three or more variables a product of linear forms need not have maximal rank. If all $d_i\le p=\operatorname{char}k$, then $\Lambda^p=0$ in $k[x_1,\dots,x_n]/(x_i^{d_i})$ for any form $\Lambda$ of degree $g\ge1$. Whenever $\Lambda^{p-1}\ne0$ and $(2p-1)g\le c$, multiplication by $\Lambda$ fails to be injective on degree $(p-1)g$. The cyclic shifts distribute different products over different blocks and allow induction one variable at a time.
\end{remark}

\begin{lemma}\label{lem:restrict}
Let $K_0/k$ be finite of degree $\nu$. If $A\otimes_kK_0$ has the matrix strong Lefschetz property over $K_0$ with matrices of size $r$, then $A$ has it over $k$ with matrices of size $\nu r$.
\end{lemma}

\begin{proof}
Identify $(A\otimes_kK_0)\otimes_{K_0}K_0^r$ with $A\otimes_kK_0^r$. The operator lies in $A_1\otimes_k\End_k(K_0^r)$, and injectivity and surjectivity are unchanged by restriction of scalars.
\end{proof}

\begin{corollary}\label{cor:tensor}
The matrix strong Lefschetz property is preserved by tensor products over $k$. In particular every monomial complete intersection over any field has it.
\end{corollary}

\begin{proof}
If $L\in A_1\otimes\Mat_r(k)$ and $L'\in B_1\otimes\Mat_{r'}(k)$ are witnesses and $k$ is infinite, Theorem~\ref{thm:tensor} gives a witness in $(A\otimes B)_1\otimes\Mat_{rr'q}(k)$. If $k$ is finite, the finitely many open conditions in that proof have a common solution over some finite extension, and Lemma~\ref{lem:restrict} applies. For the last claim start from $k[x]/(x^d)$ with $r=1$.
\end{proof}

To pass to arbitrary complete intersections we use linearizations of forms, which go back to generalized Clifford algebras \cite{Ch} and linear matrix factorizations \cite{BHS,HUB}. To keep the argument self-contained in every characteristic we follow the clock and shift construction of \cite[Section~5]{WP}.

\begin{lemma}\label{lem:root}
Let $f\in S_d$ with $d\ge1$. Over some finite extension $K_0$ of $k$ there are a nonzero finite-dimensional space $V$ and $Y\in S_1\otimes\End(V)$ with $Y^d=f\cdot\mathrm{id}_V$.
\end{lemma}

\begin{proof}
Write $d=mp^\eta$ with $p\nmid m$ if $p=\operatorname{char}k>0$, and $m=d$ otherwise. Let $K_0$ contain a primitive $m$-th root of unity $\omega$.

If $DC=\omega CD$ in a $K_0$-algebra, then $(C+D)^d=C^d+D^d$. Indeed the coefficient of $C^{m-j}D^j$ in $(C+D)^m$ is the Gaussian binomial coefficient at $\omega$, which vanishes for $0<j<m$. So $(C+D)^m=C^m+D^m$, the two summands commute, and the Frobenius identity finishes the step.

Write $f=\sum_{b=1}^N\prod_{a=0}^{d-1}\lambda_{b,a}$ with $\lambda_{b,a}\in S_1$, absorbing coefficients into $\lambda_{b,0}$. Let $V=\bigotimes_{b=1}^N K_0^d$. On the $b$-th factor, with basis indexed by $\mathbb Z/d$, put $T_b\eps_a=\lambda_{b,a}\eps_{a+1}$ and $C_b\eps_a=\omega^a\eps_a$. Then $T_b^d=\prod_a\lambda_{b,a}$ and $C_bT_b=\omega T_bC_b$. The summands $Y_b=C_1\cdots C_{b-1}T_b$ satisfy $Y_{b'}Y_b=\omega Y_bY_{b'}$ for $b<b'$, so $Y=\sum_bY_b$ has $Y^d=\sum_bY_b^d=f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Let $A=S/(f_1,\dots,f_n)$ and $B=k[y_1,\dots,y_n]/(y_1^{d_1},\dots,y_n^{d_n})$. Apply Lemma~\ref{lem:root} to each $f_i$, pass to a common finite extension $K_0$, and let the $Y_i$ act on separate tensor factors. This gives pairwise commuting $Y_i\in S_1\otimes\Mat_\rho(K_0)$ with $Y_i^{d_i}=f_i$. By Lemma~\ref{lem:restrict} we may assume $K_0=k$.

Let $P=S^\rho$, with $y_i$ acting by $Y_i$. This makes $P$ a graded module over $R=k[x,y]/(y_i^{d_i}-f_i)_i$. The ring $R$ is finite free over $S$ and $P$ is free over $S$, so $P$ is a maximal Cohen--Macaulay $R$-module. Since $R/(y)\cong A$ is Artinian, $y_1,\dots,y_n$ is a linear system of parameters of $R$, hence a regular sequence on $P$, and $P$ is free over $k[y]$ by the Auslander--Buchsbaum formula \cite[Theorem~1.3.3]{BH}. Comparing Hilbert series, $\Hilb(P/(y)P)=(1-z)^n\rho/(1-z)^n=\rho$, so the basis lies in degree zero. As $(f)=(y_1^{d_1},\dots,y_n^{d_n})$ in $R$, the quotient $P/(f)P$ is isomorphic to $A^\rho$ as a graded $A$-module and to $B^\rho$ as a graded $B$-module.

Let $\sum_iy_i\otimes C_i\in B_1\otimes\Mat_r(k)$ be a witness from Corollary~\ref{cor:tensor}. Its action on $P/(f)P\otimes k^r$ is that of $L=\sum_i\bar Y_i\otimes C_i\in A_1\otimes\Mat_{\rho r}(k)$, where $\bar Y_i$ is the image of $Y_i$.
\end{proof}

\begin{remark}
We are not aware of an earlier study of this property. An early relative is \cite[Lemma~1.1]{St}, where a different linear map may be chosen at each step and generic choices are realized by algebraically independent coefficients. Here one operator acts in all degrees. Allowing matrix coefficients in order to raise rank is familiar from noncommutative rank \cite{IQS}. The size $\rho r$ produced by the proof grows exponentially with $n$, and we do not know an application to the scalar problem.
\end{remark}

\section{Limitations and questions}\label{sec:limits}

\paragraph{More generators.} The method does not extend directly to $n+2$ or more forms. Let $A$ be a complete intersection in $n-1$ variables and impose three general relations $G_j(\ell,y)$ on $A[y]$, for a total of $n+2$ generators in $n$ variables. Even if each string separately attains the series predicted by Fr\"oberg, the strings are truncated in different degrees and their sum is often too large. For $A$ of type $(3,3,3)$ and three relations of degree $4$, the sum over strings is $(1,4,10,17,20,14,1)$ while the prediction is $(1,4,10,17,20,14)$. For types $(3,3,3)$ and $(4,4,4)$ the two disagree for every common degree between $2$ and $12$.

\paragraph{Fixed relations.} Theorem~\ref{thm:A} concerns the case in which all relations are generic. It says nothing about a fixed complete intersection, a central open problem even in characteristic zero \cite{HMNW,MN}, or about families in which some relations are fixed and only linear parameters vary, where counterexamples in positive characteristic are known \cite[Theorem~1.2]{AKOPP}.

\paragraph{Small fields.} Over $\mathbb F_2$, for $13$ of the $77$ pairs with $2\le m\le12$ and $2\le d\le8$ there is no monic $F$ for which $y$ is a strong Lefschetz element of $\mathbb F_2[u,y]/(u^m,F)$, and no triangular complete intersection of type $(3,3,3)$ as in Lemma~\ref{lem:witness} has the SLP.

\begin{question}
For every finite field $k$ and all $d_1,\dots,d_n$, is there a complete intersection of type $(d_1,\dots,d_n)$ over $k$ with the SLP? Is there a witness for Theorem~\ref{thm:B} with coefficients in the prime field?
\end{question}

\begin{question}
What is the least $r$ in Theorem~\ref{thm:D}? In particular, how does it grow with $n$ for the algebra $k[x_1,\dots,x_n]/(x_1^2,\dots,x_n^2)$ in characteristic two?
\end{question}

\section{Computational checks}\label{sec:checks}

The proofs do not depend on computation. As a safeguard, the accompanying script \texttt{anc/checks.py}, which uses only the Python standard library and exact arithmetic, tests the constructions on finite instances. Except where noted, each test runs over $\mathbb F_{2^8}$, $\mathbb F_{3^5}$, $\mathbb F_{5^3}$ and $\mathbb F_{7^3}$.
\begin{itemize}
\item Lemma~\ref{lem:interval} is checked in $120000$ cases with $m,e\le20$ and $d\le15$, and uniqueness of the minimal term in Proposition~\ref{prop:explicit} in $1155$ minors with $m,e,d\le7$.
\item With $w$ specialized at random, all powers of $y$ are checked on $200$ two-variable algebras ($m\le20$, $d\le10$) and on $13$ iterated extensions such as $(7,7,7)$, $(4,4,4,4)$ and $(2^8)$. The corresponding monomial complete intersections fail in $12$, $13$, $13$ and $11$ cases.
\item Independently, in the ambient polynomial ring, Corollary~\ref{cor:grevlex} is confirmed for $8$ types and $24$ instances of Theorem~\ref{thm:B} are confirmed.
\item Products of random linear forms have maximal rank in $252$ two-variable cases, and nested cyclic operators pass on four monomial complete intersections.
\item The identity $Y^d=f$ of Lemma~\ref{lem:root} is verified at random points in $14$ cases.
\item The numerical claims of Section~\ref{sec:limits} are recomputed.
\end{itemize}

\section*{Use of AI tools}
This work was carried out by the AI model Grok~5 in Grok Build, at the request of the contributor, \href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui (ORCID 0009-0000-7935-6525)}. The model selected the problem, found the results, developed the proofs, searched the literature, wrote the script \texttt{anc/checks.py} and drafted this text. A separate AI agent in the same project checked the proofs line by line, ran independent computations and repeated the literature search; it identified the relation to \cite{CG,Tr} discussed in Section~\ref{sec:cg}, and its corrections were incorporated. No proof assistant was used, and the results have not undergone human peer review.

\end{document}